\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,float}
\usepackage[hidelinks,bookmarksopen=true]{hyperref}

\usepackage{orcidlink}
\definecolor{ink}{HTML}{183750}
\definecolor{sea}{HTML}{007571}
\definecolor{rust}{HTML}{C45720}
\hypersetup{pdftitle={Certifying the optimality of Euclidean Steiner trees for the regular icosahedron and octahedron},pdfauthor={Marco Ripà}}

\begin{document}
\setlength\abovedisplayskip{7pt}
\setlength\belowdisplayskip{7pt}
\title{Certifying the optimality of Euclidean Steiner trees\\for the regular icosahedron and octahedron}
\author{Marco Ripà\,\orcidlink{0000-0002-6036-5541}}
\date{\vspace{-1.4em}}
\maketitle
\vspace{-1.6em}

\begin{abstract}
\noindent We certify the optimality of a previously computed Steiner tree topology for the regular icosahedron. For unit edge length, we determine the first $50$ decimal places of the minimum length for the icosahedron and the first $110$ for the regular octahedron. In both cases, the minimizing tree is unique up to isometries of the solid. Finally, we obtain an upper bound of $18.535615375$ for the regular dodecahedron.

\end{abstract}
\section{Introduction}
\enlargethispage{12pt}
We consider the problem of finding the shortest tree joining the vertices of a unit-edge Platonic solid, allowing Steiner points anywhere in $\mathbb R^3$.

Chung and Gilbert \cite{cg} determined the minimum for the regular tetrahedron in 1976. For the cube, Ouzia, Maculan and Pinto \cite[Section~8.1]{omp} reported a numerical optimum in 2020 corresponding to the length $1+3\sqrt3$ of Bridges' construction \cite{bridges}. In 2023, Pinto, Ouzia and Maculan \cite[Table~1]{pinto} reported optimality for the cube and the octahedron, leaving a positive gap for the dodecahedron and the icosahedron. In 2027, Burki \cite{burki} provided an exact proof of the optimality of Bridges' construction and deposited the programs and proof certificates on Zenodo. Table~1 gives unit-edge lengths, with the instance names from \cite{pinto} as subscripts of $M$.

Smith \cite{smith} had already considered regular polytopes in 1992. However, as Fampa and Anstreicher \cite[p.~531]{fa} observed, the estimates used to discard branches in Smith's algorithm need not be valid lower bounds. Here we certify the optimality of the icosahedral topology obtained with Smith's code in Fonseca's example \cite{fon}, prove uniqueness up to isometry for both the icosahedron and the octahedron and give an explicit upper bound for the dodecahedron.

\begin{center}
{\small\textbf{Table 1.} Euclidean Steiner minimal trees for the five Platonic solids.}\par
\smallskip
{\footnotesize\setlength{\tabcolsep}{2pt}
\renewcommand{\arraystretch}{1.17}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}|l|l|c|l|}
\hline
Solid & Minimum & Value or bounds & References\\\hline
Tetrahedron & $M_{\mathrm{tetra}}$ & $\sqrt3+\sqrt2/2$ & Chung and Gilbert (1976) \cite{cg}\\
Octahedron & $M_{\mathrm{octah}}$ & $(4.0559834207,4.0559834208)$ & Pinto et al.\ (2023), Ripà (2027)\\
Cube & $M_{\mathrm{cube}}$ & $1+3\sqrt3$ & Bridges (1994) \cite{bridges}, \cite{omp,pinto}, Burki (2027) \cite{burki}\\
Icosahedron & $M_{\mathrm{icosa}}$ & $(9.2764492013,9.2764492014)$ & Smith (1992)$^{*}$, Ripà (2027)\\
Dodecahedron & $M_{\mathrm{dodec}}$ & $(13.1067774045,18.535615375)$ & Bardamov (2026) \cite{bar}, Ripà (2027) \cite{mo}\\
\hline
\end{tabular*}}
\end{center}

\noindent{\footnotesize $^{*}$Smith's algorithm gives the candidate topology. The intervals for $M_{\mathrm{octah}}$ and $M_{\mathrm{icosa}}$ are shortened here for readability. The full bounds and uniqueness proofs are given in Section 2 of this note (Rip\`a, 2027).}

A minimum spanning tree on the dodecahedral vertices has $19$ unit edges, so Bardamov's inequality \cite[Theorem~1.1, Eq.~(1.2)]{bar} gives
\[
 M_{\mathrm{dodec}}\geq 1+\frac{18\sqrt3}{4-\sqrt2}
 +\left(\frac{\sqrt3}{4-\sqrt2}-\frac12\right)\left(1-\frac1{\sqrt2}\right)>13.1067774045.
\]

The upper bound follows from \cite{mo}. To our knowledge, the exact value remains open.

\section{The octahedron and the icosahedron}
\enlargethispage{6pt}
\textbf{Theorem 1.} The decimal expansions of $M_{\mathrm{octah}}$ and $M_{\mathrm{icosa}}$ begin as follows, with the second line continuing the first one for $M_{\mathrm{octah}}$.
\[
\begin{aligned}
M_{\mathrm{octah}}&=4.0559834207992441371083954608623601943409424016510879823\\[-2pt]
&\phantom{4.}4712141122233001003944270114450821184932298863223444118\ldots\\[2pt]
M_{\mathrm{icosa}}&=9.27644920137768099038935697841766341693897753055285\ldots
\end{aligned}
\]

In both cases, the full topology of a minimizing tree is unique up to isometries of the solid.

\textit{Proof.} Let $n\in\{6,12\}$ be the number of terminals. By the structure theorem for Euclidean Steiner trees \cite{fa}, every Steiner point has degree three and each terminal has degree at most three. By adding zero-length edges we can turn a terminal of degree two or three into a leaf, with one or two trivalent vertices at the same position. Thus, it suffices to consider full trees with $n$ labelled leaves, $n-2$ internal vertices and $2n-3$ edges, allowing coincident vertices.

Denote the terminals by $P_0,\ldots,P_{n-1}$ and the Steiner points by $P_n,\ldots,P_{2n-3}$. Direct the edges away from $P_0$ and assign to the terminals vectors $f_0,\ldots,f_{n-1}\in\mathbb R^3$ whose sum is zero. For every directed edge $(u,v)$, let $F_{uv}$ be the sum of the vectors of all terminals on the side containing $v$. If $\|F_{uv}\|\leq 1$ for every edge, then
\[
 \sum_i P_i\cdot f_i
 =\sum_{(u,v)}F_{uv}\cdot(P_v-P_u)
 \leq\sum_{(u,v)}\|P_v-P_u\|,
\]
since the terms at every internal vertex cancel and the coefficient of $P_0$ is $-\sum_{i\ne0} f_i=f_0$. The left-hand side is therefore a lower bound for every realization of the given tree, even if some edges have length zero.

We use rational vectors and check their sums by integer arithmetic. Conversely, rational coordinates for the Steiner points give an upper bound by rounding the edge lengths upwards. To certify the digits displayed above we check that both bounds lie strictly between the displayed truncation and the next multiple of $10^{-110}$ for $M_{\mathrm{octah}}$ or $10^{-50}$ for $M_{\mathrm{icosa}}$.

For the octahedron, let $e_1,e_2,e_3$ be the standard basis vectors of $\mathbb R^3$. We label the vertices $e_1,-e_1,e_2,-e_2,e_3,-e_3$ from zero in the given order and divide all lengths by $\sqrt2$ to obtain unit edge length. Starting with the unique tree on three leaves, insert each successive terminal by subdividing an edge and attaching the new leaf there. Deleting that leaf and suppressing its neighbour reverses this step uniquely. The $3\cdot5\cdot7=105$ trees fall into eight orbits of sizes $1,6,6,8,12,24,24,24$ under the $48$ signed coordinate permutations.

For seven orbits ($81$ trees), vectors with denominator $10^9$ give a lower bound exceeding $4.056$. A representative of the remaining orbit has edges
\[
 (2,6),\ (0,7),\ (3,7),\ (1,8),\ (6,8),\ (4,8),\ (6,9),\ (7,9),\ (5,9).
\]

For this tree, we use denominator $10^{125}$ for both the junctions and the vectors. Squaring the positive bounds removes the factor $\sqrt2$ in the comparison and certifies the stated digits of $M_{\mathrm{octah}}$.

For the icosahedron, we obtain $P_0,\ldots,P_{11}$ by taking every $(i,j)\in\{-1,1\}^2$ in lexicographic order and listing $\big(0,i/2,j(1+\sqrt5)/4\big)$ followed by its two successive cyclic shifts $(x,y,z)\mapsto(y,z,x)$.

There are $19!!=654729075$ full trees on these twelve labelled leaves. To reduce the enumeration, observe that every such tree has an internal vertex whose removal leaves three components with at most six terminals each. Starting at any internal vertex, move into a component containing more than six leaves whenever possible. The reverse component then contains fewer than six leaves, so no edge is traversed twice and the walk terminates.

For each such partition we encode a part by summing $2^i$ over its labels $i$ and retain the least sorted triple in its orbit. Comparing squared distances in $\mathbb Q(\sqrt5)$ gives $120$ permutations, each induced by an isometry since the vertices affinely span $\mathbb R^3$.

Recursively split each part into two nonempty sets, keeping the least label in the first, until only singletons remain. This gives every rooted binary branch exactly once and, upon joining the three branches, all full trees up to isometry, possibly with repetitions. For every integer $k$ with $1\leq k\leq6$, a part of size $k$ gives $(2k-3)!!$ branches by the same insertion argument, now including the stem and taking $(-1)!!=1$.
\begin{center}
\small
\textbf{Table 2.} Enumeration for the regular icosahedron.\par
\renewcommand{\arraystretch}{1.12}\begin{tabular}{|l|r|}
\hline
Partition representatives & $730$\\
Combinations of three branches & $11139660$\\
Combinations with a certified lower bound above $9.27645$ & $11139657$\\
Remaining combinations & $3$\\
Remaining orbits & $1$\\\hline
\end{tabular}
\end{center}

For this exclusion test, we use vectors with denominator $10^{12}$. Since the lower bound is linear in $\sqrt5$, we use the appropriate endpoint of
\[
 2236067977499789<10^{15}\sqrt5<2236067977499790
\]
according to the sign of its coefficient.

Deleting any edge splits the leaves into two sets. The complete list of splits determines the tree since the sides avoiding leaf $0$ are nested or disjoint and their inclusion relations recover the rooted branches. The three remaining lists agree up to isometry, as does the list obtained from \cite{fon}. One representative has edges
\begin{center}\small
\renewcommand{\arraystretch}{1.14}\begin{tabular}{|c|c|c|c|c|c|c|}\hline
$(0,12)$&$(1,14)$&$(2,16)$&$(3,13)$&$(4,15)$&$(5,20)$&$(6,15)$\\
$(7,21)$&$(8,13)$&$(9,18)$&$(10,18)$&$(11,19)$&$(12,17)$&$(12,21)$\\
$(13,14)$&$(14,17)$&$(15,16)$&$(16,17)$&$(18,19)$&$(19,20)$&$(20,21)$\\\hline
\end{tabular}
\end{center}

For this tree, we use denominator $10^{60}$ for both the junctions and the vectors, enclosing $\sqrt5$ between consecutive multiples of $10^{-75}$. The interval certifies the $50$ digits of $M_{\mathrm{icosa}}$ and lies strictly below $9.27645$. \hfill$\square$

\textbf{Corollary.} For both the regular icosahedron and the regular octahedron, the Euclidean Steiner minimal tree is unique up to isometries of the solid.

\textit{Proof.}
Place the centre at the origin and denote the circumradius by $r$. For the unit-edge icosahedron and octahedron we have $r^2=(5+\sqrt5)/8$ and $r^2=1/2$, respectively, so $r<1$ in both cases. Contract zero-length edges and suppress redundant degree-two vertices. Every minimum tree lies in the convex hull of its terminals since projection onto the hull cannot lengthen any edge and strictly shortens every edge with exactly one endpoint in the hull.

Since the minimum interterminal distance is one, for any two distinct terminals $P$ and $Q$ we have
\[
 -\frac{P}{r}\cdot(Q-P)=\frac{\|Q-P\|^2}{2r}\geq\frac{\|Q-P\|}{2r}.
\]
By the triangle inequality, for every point $X$ in the hull we have $(-P/r)\cdot(X-P)\geq\|X-P\|/(2r)$. Since $1/(2r)>1/2$, every incident edge makes an angle less than $60^\circ$ with the inward radial direction. If two edges meet at an angle $\theta<120^\circ$, joining them to a new point on the bisector at distance $t\geq0$ from $P$ and connecting it to $P$ gives a right derivative of $1-2\cos(\theta/2)<0$ at $t=0$, contradicting minimality. Hence, every terminal is a leaf and the reduced minimizing tree is full.

By Theorem 1, we may apply an isometry so that two minimizing trees have the same labelled topology. Replacing each Steiner point by the midpoint of its two positions cannot increase the total length. Thus, equality holds in the triangle inequality for every edge and corresponding edges are parallel. Root the tree at any Steiner point. Starting from the leaves, each pair of fixed children determines its parent as the intersection of two lines meeting at $120^\circ$, which fixes all Steiner points. \hfill$\square$

\section{The dodecahedron}
For every $(i,j)\in\{-1,1\}^2$ in lexicographic order, list the points below (minus sign first), followed by the two successive cyclic shifts of the last point.
\[
\left(\frac{i(1+\sqrt5)}4,\frac{j(1+\sqrt5)}4,\pm\frac{1+\sqrt5}4\right),\quad
\left(0,\frac i2,\frac{j(3+\sqrt5)}4\right).
\]

Together with the $18$ rational junctions and $37$ edges of \cite{mo}, reproduced in \texttt{dodeca.py}, these give a connected graph on $38$ vertices, hence a tree. Truncating the terminal coordinates to $30$ decimal places moves each vertex by less than $2\cdot10^{-30}$. Allowing $4\cdot10^{-30}$ per edge for endpoint errors and a further $10^{-30}$ for the integer square root places the length of this particular tree strictly between $18.5356153749916000$ and $18.5356153749916001$. Consequently, \mbox{$M_{\mathrm{dodec}}<18.535615375$}.
\begin{figure}[H]\centering
\begin{tikzpicture}[scale=1,line cap=round,line join=round]
\coordinate (p0) at (0.2542,-3.0500);
\coordinate (p1) at (-1.4694,-2.9534);
\coordinate (p2) at (-3.0431,-1.2123);
\coordinate (p3) at (0.2542,-0.3192);
\coordinate (p4) at (-2.2921,2.4980);
\coordinate (p5) at (3.0431,-0.4755);
\coordinate (p6) at (-0.2542,0.3192);
\coordinate (p7) at (2.2921,-2.4980);
\coordinate (p8) at (-3.0431,0.4755);
\coordinate (p9) at (-0.2542,3.0500);
\coordinate (p10) at (1.4694,2.9534);
\coordinate (p11) at (3.0431,1.2123);
\coordinate (p12) at (0.2236,-2.0957);
\coordinate (p13) at (-1.4109,-0.7400);
\coordinate (p14) at (-1.2799,-1.8756);
\coordinate (p15) at (-1.5335,0.4199);
\coordinate (p16) at (-1.9786,-0.8131);
\coordinate (p17) at (-0.9152,-1.6546);
\coordinate (p18) at (1.3995,2.1943);
\coordinate (p19) at (2.2879,1.1115);
\coordinate (p20) at (2.2979,-0.4558);
\coordinate (p21) at (1.6404,-1.6094);
\draw[gray!53,thin,dashed] (p1)--(p0);
\draw[gray!53,thin,dashed] (p2)--(p0);
\draw[gray!53,thin,dashed] (p2)--(p1);
\draw[gray!53,thin] (p3)--(p1);
\draw[gray!53,thin,dashed] (p4)--(p2);
\draw[gray!53,thin,dashed] (p5)--(p0);
\draw[gray!53,thin,dashed] (p6)--(p0);
\draw[gray!53,thin,dashed] (p6)--(p2);
\draw[gray!53,thin,dashed] (p6)--(p4);
\draw[gray!53,thin,dashed] (p6)--(p5);
\draw[gray!53,thin,dashed] (p7)--(p0);
\draw[gray!53,thin] (p7)--(p1);
\draw[gray!53,thin] (p7)--(p3);
\draw[gray!53,thin,dashed] (p7)--(p5);
\draw[gray!53,thin] (p8)--(p1);
\draw[gray!53,thin] (p8)--(p2);
\draw[gray!53,thin] (p8)--(p3);
\draw[gray!53,thin] (p8)--(p4);
\draw[gray!53,thin] (p9)--(p3);
\draw[gray!53,thin] (p9)--(p4);
\draw[gray!53,thin] (p9)--(p8);
\draw[gray!53,thin,dashed] (p10)--(p4);
\draw[gray!53,thin,dashed] (p10)--(p5);
\draw[gray!53,thin,dashed] (p10)--(p6);
\draw[gray!53,thin] (p10)--(p9);
\draw[gray!53,thin] (p11)--(p3);
\draw[gray!53,thin,dashed] (p11)--(p5);
\draw[gray!53,thin] (p11)--(p7);
\draw[gray!53,thin] (p11)--(p9);
\draw[gray!53,thin] (p11)--(p10);
\draw[white,line width=2.9pt] (p6)--(p15);\draw[sea,line width=1.35pt] (p6)--(p15);
\draw[white,line width=2.9pt] (p15)--(p16);\draw[sea,line width=1.35pt] (p15)--(p16);
\draw[white,line width=2.9pt] (p4)--(p15);\draw[sea,line width=1.35pt] (p4)--(p15);
\draw[white,line width=2.9pt] (p2)--(p16);\draw[sea,line width=1.35pt] (p2)--(p16);
\draw[white,line width=2.9pt] (p0)--(p12);\draw[sea,line width=1.35pt] (p0)--(p12);
\draw[white,line width=2.9pt] (p5)--(p20);\draw[sea,line width=1.35pt] (p5)--(p20);
\draw[white,line width=2.9pt] (p16)--(p17);\draw[sea,line width=1.35pt] (p16)--(p17);
\draw[white,line width=2.9pt] (p10)--(p18);\draw[sea,line width=1.35pt] (p10)--(p18);
\draw[white,line width=2.9pt] (p12)--(p17);\draw[sea,line width=1.35pt] (p12)--(p17);
\draw[white,line width=2.9pt] (p12)--(p21);\draw[sea,line width=1.35pt] (p12)--(p21);
\draw[white,line width=2.9pt] (p20)--(p21);\draw[sea,line width=1.35pt] (p20)--(p21);
\draw[white,line width=2.9pt] (p19)--(p20);\draw[sea,line width=1.35pt] (p19)--(p20);
\draw[white,line width=2.9pt] (p18)--(p19);\draw[sea,line width=1.35pt] (p18)--(p19);
\draw[white,line width=2.9pt] (p14)--(p17);\draw[sea,line width=1.35pt] (p14)--(p17);
\draw[white,line width=2.9pt] (p7)--(p21);\draw[sea,line width=1.35pt] (p7)--(p21);
\draw[white,line width=2.9pt] (p11)--(p19);\draw[sea,line width=1.35pt] (p11)--(p19);
\draw[white,line width=2.9pt] (p9)--(p18);\draw[sea,line width=1.35pt] (p9)--(p18);
\draw[white,line width=2.9pt] (p1)--(p14);\draw[sea,line width=1.35pt] (p1)--(p14);
\draw[white,line width=2.9pt] (p13)--(p14);\draw[sea,line width=1.35pt] (p13)--(p14);
\draw[white,line width=2.9pt] (p8)--(p13);\draw[sea,line width=1.35pt] (p8)--(p13);
\draw[white,line width=2.9pt] (p3)--(p13);\draw[sea,line width=1.35pt] (p3)--(p13);
\fill[ink] (p0) circle (2.1pt);
\fill[ink] (p1) circle (2.1pt);
\fill[ink] (p2) circle (2.1pt);
\fill[ink] (p3) circle (2.1pt);
\fill[ink] (p4) circle (2.1pt);
\fill[ink] (p5) circle (2.1pt);
\fill[ink] (p6) circle (2.1pt);
\fill[ink] (p7) circle (2.1pt);
\fill[ink] (p8) circle (2.1pt);
\fill[ink] (p9) circle (2.1pt);
\fill[ink] (p10) circle (2.1pt);
\fill[ink] (p11) circle (2.1pt);
\fill[rust] (p12) circle (1.65pt);
\fill[rust] (p13) circle (1.65pt);
\fill[rust] (p14) circle (1.65pt);
\fill[rust] (p15) circle (1.65pt);
\fill[rust] (p16) circle (1.65pt);
\fill[rust] (p17) circle (1.65pt);
\fill[rust] (p18) circle (1.65pt);
\fill[rust] (p19) circle (1.65pt);
\fill[rust] (p20) circle (1.65pt);
\fill[rust] (p21) circle (1.65pt);
\end{tikzpicture}\hspace{12mm}\begin{tikzpicture}[scale=1,line cap=round,line join=round]
\coordinate (p0) at (-1.3946,0.4586);
\coordinate (p1) at (-1.3946,2.7595);
\coordinate (p2) at (-1.0812,-1.6937);
\coordinate (p3) at (-2.6114,1.2658);
\coordinate (p4) at (0.5742,1.4535);
\coordinate (p5) at (2.1043,-0.0840);
\coordinate (p6) at (2.1043,2.2168);
\coordinate (p7) at (-1.0812,2.0291);
\coordinate (p8) at (3.0500,0.3877);
\coordinate (p9) at (-0.5742,-2.8755);
\coordinate (p10) at (-2.1043,-2.2168);
\coordinate (p11) at (-2.1043,0.0840);
\coordinate (p12) at (1.0812,-2.0291);
\coordinate (p13) at (-3.0500,-0.3877);
\coordinate (p14) at (0.5742,2.8755);
\coordinate (p15) at (1.3946,-2.7595);
\coordinate (p16) at (1.3946,-0.4586);
\coordinate (p17) at (1.0812,1.6937);
\coordinate (p18) at (2.6114,-1.2658);
\coordinate (p19) at (-0.5742,-1.4535);
\coordinate (p20) at (-0.8107,0.3215);
\coordinate (p21) at (-1.3020,2.3748);
\coordinate (p22) at (-0.4303,-1.0179);
\coordinate (p23) at (-2.2841,1.3032);
\coordinate (p24) at (0.1685,1.4014);
\coordinate (p25) at (2.1483,1.5262);
\coordinate (p26) at (-0.1330,-2.3611);
\coordinate (p27) at (-0.5804,-2.7821);
\coordinate (p28) at (-2.0225,-2.0613);
\coordinate (p29) at (-1.9940,0.5747);
\coordinate (p30) at (0.8858,-1.3359);
\coordinate (p31) at (-2.4977,0.3581);
\coordinate (p32) at (-2.9671,-0.3886);
\coordinate (p33) at (-0.0007,2.3783);
\coordinate (p34) at (1.1343,-2.2229);
\coordinate (p35) at (1.5684,-0.2886);
\coordinate (p36) at (1.5236,1.0946);
\coordinate (p37) at (2.0342,-1.2637);
\draw[gray!53,thin,dashed] (p2)--(p0);
\draw[gray!53,thin,dashed] (p3)--(p0);
\draw[gray!53,thin,dashed] (p3)--(p1);
\draw[gray!53,thin,dashed] (p4)--(p0);
\draw[gray!53,thin,dashed] (p5)--(p4);
\draw[gray!53,thin] (p7)--(p1);
\draw[gray!53,thin,dashed] (p8)--(p5);
\draw[gray!53,thin] (p8)--(p6);
\draw[gray!53,thin,dashed] (p10)--(p2);
\draw[gray!53,thin] (p10)--(p9);
\draw[gray!53,thin] (p11)--(p7);
\draw[gray!53,thin,dashed] (p12)--(p2);
\draw[gray!53,thin,dashed] (p12)--(p5);
\draw[gray!53,thin,dashed] (p13)--(p3);
\draw[gray!53,thin,dashed] (p13)--(p10);
\draw[gray!53,thin] (p13)--(p11);
\draw[gray!53,thin,dashed] (p14)--(p1);
\draw[gray!53,thin,dashed] (p14)--(p4);
\draw[gray!53,thin,dashed] (p14)--(p6);
\draw[gray!53,thin] (p15)--(p9);
\draw[gray!53,thin,dashed] (p15)--(p12);
\draw[gray!53,thin] (p17)--(p6);
\draw[gray!53,thin] (p17)--(p7);
\draw[gray!53,thin] (p17)--(p16);
\draw[gray!53,thin] (p18)--(p8);
\draw[gray!53,thin] (p18)--(p15);
\draw[gray!53,thin] (p18)--(p16);
\draw[gray!53,thin] (p19)--(p9);
\draw[gray!53,thin] (p19)--(p11);
\draw[gray!53,thin] (p19)--(p16);
\draw[white,line width=2.9pt] (p0)--(p20);\draw[sea,line width=1.35pt] (p0)--(p20);
\draw[white,line width=2.9pt] (p4)--(p24);\draw[sea,line width=1.35pt] (p4)--(p24);
\draw[white,line width=2.9pt] (p20)--(p22);\draw[sea,line width=1.35pt] (p20)--(p22);
\draw[white,line width=2.9pt] (p20)--(p24);\draw[sea,line width=1.35pt] (p20)--(p24);
\draw[white,line width=2.9pt] (p2)--(p22);\draw[sea,line width=1.35pt] (p2)--(p22);
\draw[white,line width=2.9pt] (p22)--(p30);\draw[sea,line width=1.35pt] (p22)--(p30);
\draw[white,line width=2.9pt] (p5)--(p30);\draw[sea,line width=1.35pt] (p5)--(p30);
\draw[white,line width=2.9pt] (p12)--(p30);\draw[sea,line width=1.35pt] (p12)--(p30);
\draw[white,line width=2.9pt] (p24)--(p33);\draw[sea,line width=1.35pt] (p24)--(p33);
\draw[white,line width=2.9pt] (p14)--(p33);\draw[sea,line width=1.35pt] (p14)--(p33);
\draw[white,line width=2.9pt] (p3)--(p23);\draw[sea,line width=1.35pt] (p3)--(p23);
\draw[white,line width=2.9pt] (p21)--(p33);\draw[sea,line width=1.35pt] (p21)--(p33);
\draw[white,line width=2.9pt] (p21)--(p23);\draw[sea,line width=1.35pt] (p21)--(p23);
\draw[white,line width=2.9pt] (p10)--(p28);\draw[sea,line width=1.35pt] (p10)--(p28);
\draw[white,line width=2.9pt] (p1)--(p21);\draw[sea,line width=1.35pt] (p1)--(p21);
\draw[white,line width=2.9pt] (p23)--(p31);\draw[sea,line width=1.35pt] (p23)--(p31);
\draw[white,line width=2.9pt] (p28)--(p32);\draw[sea,line width=1.35pt] (p28)--(p32);
\draw[white,line width=2.9pt] (p8)--(p25);\draw[sea,line width=1.35pt] (p8)--(p25);
\draw[white,line width=2.9pt] (p13)--(p32);\draw[sea,line width=1.35pt] (p13)--(p32);
\draw[white,line width=2.9pt] (p15)--(p34);\draw[sea,line width=1.35pt] (p15)--(p34);
\draw[white,line width=2.9pt] (p27)--(p28);\draw[sea,line width=1.35pt] (p27)--(p28);
\draw[white,line width=2.9pt] (p31)--(p32);\draw[sea,line width=1.35pt] (p31)--(p32);
\draw[white,line width=2.9pt] (p6)--(p25);\draw[sea,line width=1.35pt] (p6)--(p25);
\draw[white,line width=2.9pt] (p34)--(p37);\draw[sea,line width=1.35pt] (p34)--(p37);
\draw[white,line width=2.9pt] (p9)--(p27);\draw[sea,line width=1.35pt] (p9)--(p27);
\draw[white,line width=2.9pt] (p26)--(p34);\draw[sea,line width=1.35pt] (p26)--(p34);
\draw[white,line width=2.9pt] (p26)--(p27);\draw[sea,line width=1.35pt] (p26)--(p27);
\draw[white,line width=2.9pt] (p29)--(p31);\draw[sea,line width=1.35pt] (p29)--(p31);
\draw[white,line width=2.9pt] (p18)--(p37);\draw[sea,line width=1.35pt] (p18)--(p37);
\draw[white,line width=2.9pt] (p25)--(p36);\draw[sea,line width=1.35pt] (p25)--(p36);
\draw[white,line width=2.9pt] (p35)--(p37);\draw[sea,line width=1.35pt] (p35)--(p37);
\draw[white,line width=2.9pt] (p7)--(p29);\draw[sea,line width=1.35pt] (p7)--(p29);
\draw[white,line width=2.9pt] (p19)--(p26);\draw[sea,line width=1.35pt] (p19)--(p26);
\draw[white,line width=2.9pt] (p11)--(p29);\draw[sea,line width=1.35pt] (p11)--(p29);
\draw[white,line width=2.9pt] (p35)--(p36);\draw[sea,line width=1.35pt] (p35)--(p36);
\draw[white,line width=2.9pt] (p17)--(p36);\draw[sea,line width=1.35pt] (p17)--(p36);
\draw[white,line width=2.9pt] (p16)--(p35);\draw[sea,line width=1.35pt] (p16)--(p35);
\fill[ink] (p0) circle (2.1pt);
\fill[ink] (p1) circle (2.1pt);
\fill[ink] (p2) circle (2.1pt);
\fill[ink] (p3) circle (2.1pt);
\fill[ink] (p4) circle (2.1pt);
\fill[ink] (p5) circle (2.1pt);
\fill[ink] (p6) circle (2.1pt);
\fill[ink] (p7) circle (2.1pt);
\fill[ink] (p8) circle (2.1pt);
\fill[ink] (p9) circle (2.1pt);
\fill[ink] (p10) circle (2.1pt);
\fill[ink] (p11) circle (2.1pt);
\fill[ink] (p12) circle (2.1pt);
\fill[ink] (p13) circle (2.1pt);
\fill[ink] (p14) circle (2.1pt);
\fill[ink] (p15) circle (2.1pt);
\fill[ink] (p16) circle (2.1pt);
\fill[ink] (p17) circle (2.1pt);
\fill[ink] (p18) circle (2.1pt);
\fill[ink] (p19) circle (2.1pt);
\fill[rust] (p20) circle (1.65pt);
\fill[rust] (p21) circle (1.65pt);
\fill[rust] (p22) circle (1.65pt);
\fill[rust] (p23) circle (1.65pt);
\fill[rust] (p24) circle (1.65pt);
\fill[rust] (p25) circle (1.65pt);
\fill[rust] (p26) circle (1.65pt);
\fill[rust] (p27) circle (1.65pt);
\fill[rust] (p28) circle (1.65pt);
\fill[rust] (p29) circle (1.65pt);
\fill[rust] (p30) circle (1.65pt);
\fill[rust] (p31) circle (1.65pt);
\fill[rust] (p32) circle (1.65pt);
\fill[rust] (p33) circle (1.65pt);
\fill[rust] (p34) circle (1.65pt);
\fill[rust] (p35) circle (1.65pt);
\fill[rust] (p36) circle (1.65pt);
\fill[rust] (p37) circle (1.65pt);
\end{tikzpicture}
\par\smallskip
\parbox{.95\linewidth}{\small\textbf{Figure 1.} The trees for the icosahedron (left) and the dodecahedron (right). Dark points are terminals and orange points are Steiner points. Crossings in these projections do not represent additional vertices.}
\end{figure}

\section{Computational verification}
To find trial vectors we repeatedly minimize a weighted sum of squared edge lengths with the terminals fixed. For a real parameter $h>0$, we assign to each edge of current length $d$ the weight $(d^2+h)^{-1/2}$ and decrease $h$ in stages. At the new positions, the weighted displacements satisfy conservation in exact arithmetic. We rescale and round the terminal vectors and set one equal to the negative sum of the others. A numerical estimate alone never eliminates a tree.

For a common denominator $q\in\mathbb Z_{>0}$, we check that the sum of the squares of the three integer numerators on every edge is at most $q^2$. For the upper bound we enclose each coordinate in grid units of $1/q$. We square the largest possible absolute difference in each coordinate, sum the three squares, take the integer square root and add one grid unit.

\newpage
Run the following commands in the directory containing the supplementary files, with assertions enabled. The computation uses GNU C++17 with OpenMP and signed $128$-bit integers, Python 3.10 or later, NumPy and mpmath.
\begin{verbatim}
g++ -std=c++17 -O3 -fopenmp -ftrapv exhaustive.cpp -o check
OMP_NUM_THREADS=8 ./check 2> enumeration.log
python3 verify.py
python3 octa.py
python3 dodeca.py
\end{verbatim}

The C++ program regenerates the exclusion proofs and writes all exceptions to \texttt{isolated}. The log alone cannot certify exclusions. For the integer tests ($q=10^{12}$) each trial component is bounded by $2q$ before rounding. At most eleven vectors are summed. Each terminal has only one coordinate of each nonzero type, so the two signed sums of integer components have absolute value at most $44q$ each, including the balancing terminal. Thus, the scaled comparisons in \texttt{exhaustive.cpp} have magnitude below $10^{38}<2^{127}-1$.

The Python verifier independently counts partition representatives and branch combinations, compares the exceptional split sets and checks the bounds using \texttt{edges.txt}, \texttt{steiner.txt} and \texttt{dual.txt}. The last two files store integer numerators following the vertex label. For the octahedron, the script generates and checks its own witnesses. Floating-point variation may affect witness generation. Every stated bound requires the integer tests to pass.

\textbf{Computational assistance.} The present technical note, including the accompanying computational proofs and source code, has been prepared with the assistance of OpenAI's ChatGPT.
\end{document}